\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=26mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,xcolor,fancyhdr}
\definecolor{ink}{HTML}{123957}
\definecolor{accent}{HTML}{00716A}
\newcommand{\head}[1]{\par\medskip{\large\sffamily\bfseries\color{ink}#1\par}\smallskip}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\nn}[2]{\lVert #1\rVert_{#2}}
\newcommand{\id}{\mathbf 1}
\selectfont
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Lin Tao},pdftitle={Preparing the QWZ band under pointwise stability}}
\begin{document}
{\LARGE\sffamily\bfseries\color{ink}Preparing the QWZ band under pointwise stability\par}
\medskip
{\color{accent}\sffamily 19 December 2026\quad /\quad Periodic preparation and twisted grids}
\par\smallskip {\sffamily Lin Tao\\ Independent Researcher, Shanghai, China\\ teller.lin@outlook.com\\ ORCID: 0009-0004-1291-515X\par}
\head{1\quad Result and model}
At fixed global squared fidelity threshold $0<f_*<1$, the minimum common range on the unshifted grid is $\Theta(\log L)$. Theorem 1 uses reflection and real polynomials. Theorem 2 in Appendix A proves a uniform lower bound for arbitrary boundary twists by winding parity. Its companion construction is limited to the common shifts specified in Appendix A.4. Neither lower bound requires a uniform damping rate.

Take two fermionic orbitals per cell on the periodic $L\times L$ square. Each momentum component runs over $2\pi j/L$, $0\le j<L$. The pure target $\Psi_0$ fills the lower band of
\[
 H_0(k)=d(k)\cdot\sigma,\qquad
 d(k)=(\sin k_x,\sin k_y,1+\cos k_x+\cos k_y).
\]
For the stationary state $\rho_L$ set $F_L=\langle\Psi_0|\rho_L|\Psi_0\rangle$. The loss is $-\log F_L$, infinite at zero. All logarithms are natural.

The Gaussian Lindblad generator respects translations and gauge rotations. It has a number-preserving quadratic symbol $h=h^\dagger$ and linear creation and annihilation jumps. In particle covariance conventions the gain and loss symbols $G_\pm$ are sums of amplitude outer products. Keep the Laurent displacement ranges
\[
 R=R_*=\max(R_{\rm amp},R_H),\qquad R_{\rm Gram}\le 2R_{\rm amp}.
\]
Here $R_{\rm amp}$ caps each amplitude column and $R_H$ caps $h$. Products add displacement bounds. The proof uses the resulting row degrees, and the construction below even obeys the stated support bounds in lattice $\ell^1$ distance.

Assume a unique Gaussian stationary state and require $A=-ih-(G_++G_-)/2$ to have eigenvalues of strictly negative real part at each physical momentum. All coefficients may vary with $L$. No common decay rate is imposed.

\textbf{Theorem 1 (unshifted grid).} Put $n=16R+1$, $D=2n+1$, $K=6e$. For $L>64R+6$,
\begin{equation}
 \boxed{\displaystyle -\log F_L\ge
 \frac{L}{36^2(2D+1)}K^{-(4n+2D)}.}
 \label{main}
\end{equation}
For $L\le64R+6$ one has $R\ge\max\{0,\lceil(L-6)/64\rceil\}$. The split is sufficient and makes no optimality claim for its numerical constants.
\newpage
\head{2\quad From the many-body overlap to a scalar on one row}
Uniqueness within the Gaussian class gives translation and gauge invariance since both symmetries preserve Gaussian stationarity. Thus the covariance $C_{ab}(k)=\langle c_b^\dagger(k)c_a(k)\rangle$ is momentum diagonal and anomalous contractions vanish. Let $n_-,n_+$ be the commuting band number projections at one momentum. The local target projector is $P_k=n_-(1-n_+)$. Wick expansion of the product of these even operators has no contractions between different momenta. Hence
\[
 f_k=\langle P_k\rangle,\qquad \delta_k=1-f_k,\qquad F_L=\prod_k f_k.
\]
The distinction between lower-band occupation and $f_k$ matters even for a Gaussian state. A doubly occupied block has unit lower-band occupation and zero target weight. The two operator inequalities
\[
 1-n_-\le 1-P_k,\qquad n_+\le 1-P_k
\]
hold on the four joint number eigenstates. They require no factorization within a block.

On $k=(\theta,0)$ write $t=|d|^2=5+4\cos\theta$ and $s=-\tr(H_0 C)$. In the band basis $s=\sqrt t\,\langle n_--n_+\rangle$. Consequently
\[
 |s|\le\sqrt t,\qquad
 0\le\sqrt t-s=\sqrt t\,\langle 1-n_-+n_+\rangle\le 2\sqrt t\,\delta_k.
\]
Use row indices modulo $L$, and define $r_j=(s_j+s_{-j})/2$ and $b_j=(\delta_j+\delta_{-j})/2$. Since $t_{-j}=t_j$, multiplication by $0\le\sqrt{t_j}+r_j\le2\sqrt{t_j}$ yields
\begin{equation}
 0\le t_j-r_j^2\le4t_j b_j\le36b_j,\qquad
 \sum_j b_j=\sum_j\delta_j\le-\log F_L.\label{row}
\end{equation}
Reflection permutes the full row, including self-paired points. The last step uses $1-f\le-\log f$ and drops nonnegative contributions from other rows.

\head{3\quad Where stability enters}
In the convention with dissipator $J\rho J^\dagger-\{J^\dagger J,\rho\}/2$, the canonical anticommutation relations give the gain term $G_+-\{G_+,C\}/2$ and loss term $-\{G_-,C\}/2$ in $\dot C$. Adding $-i[h,C]$ gives at stationarity
\[
 \mathcal M(C)=G_+,\qquad \mathcal M(X)=-AX-XA^\dagger.
\]
Use the real four-dimensional Hermitian space with basis $\id,\sigma_x,\sigma_y,\sigma_z$. At one sample, $\mathcal M(X)=0$ makes $e^{uA}Xe^{uA^\dagger}$ constant. The exponential tends to zero as $u\to\infty$ even for a defective Hurwitz matrix, so $X=0$. This proves invertibility separately at each sample and finishes the use of stability in the lower bound.
\newpage
\head{4\quad Clearing the denominator on the sampled grid}
Represent $h$ by a Hermitian Laurent symbol, symmetrizing with its adjoint if necessary. This preserves its grid values and range. The amplitude Grams are Hermitian on the entire circle. The real matrix of $\mathcal M$ and the coordinates of $G_+$ thus have real trigonometric entries of degree at most $2R$. Its determinant $B$ and the four column-replacement determinants have degree at most $8R$. Contracting the latter with $-H_0$ gives a real numerator $N$ of degree at most $8R+1$ with $s_j=N(\theta_j)/B(\theta_j)$.

Use the reflection average to define
\begin{align*}
 p_0(t)&=\tfrac12\big[N(\theta)B(-\theta)+N(-\theta)B(\theta)\big],\\
 q_0(t)&=B(\theta)B(-\theta).
\end{align*}
Both right sides are real and even. The cosine recurrence and $\cos\theta=(t-5)/4$ give ordinary polynomials with real coefficients of degrees at most $n$ and $n-1$, respectively. Only the determinants have been continued off the grid.

Divide both polynomials by $M=\max_j|q_0(t_j)|>0$, calling the results $p,q$. Then $p(t_j)=q(t_j)r_j$, $0<|q(t_j)|\le1$, and $\max_j|q(t_j)|=1$. For $W=p^2-tq^2$ of degree at most $D$, equation~\eqref{row} gives
\begin{equation}
 |W(t_j)|^2=|q(t_j)|^4(t_j-r_j^2)^2\le36^2 b_j^2\le36^2 b_j.
 \label{clear}
\end{equation}
A small denominator can hide a large physical error at one point. We need only the displayed direction, which bounds the cleared residual by physical loss.

\head{5\quad A real interval where cancellation is impossible}
Write $I=[1,9]$, $J=[-7,-1]$, with supremum norms. For a polynomial $U$ of degree at most $m$, either interval controls the other with factor $K^m$. Indeed interpolate at $m+1$ equidistant points in the source interval of length $a\ge6$. For $m\ge1$ the absolute sum of Lagrange basis values on the destination interval is at most
\[
 \left(\frac{16m}{a}\right)^m\sum_{i=0}^m\frac1{i!(m-i)!}
 =\left(\frac{16m}{a}\right)^m\frac{2^m}{m!}
 \le (32e/a)^m\le K^m .
\]
Each numerator factor is at most 16 in modulus. The node spacing is $a/m$, and $m!\ge(m/e)^m$. Constants satisfy the claim directly.

Now $\nn qI\ge1$ implies $\nn qJ\ge K^{-n}$. For real $t\in J$,
$W(t)=p(t)^2+|t|q(t)^2\ge q(t)^2$. Thus
\begin{equation}
 \nn WI\ge K^{-D}\nn WJ\ge K^{-(D+2n)}.\label{real}
\end{equation}
No covariance or rational function needs to exist on $J$.
\newpage
\head{6\quad Exact sampling and the range lower bound}
Expand $W(5+4\cos\theta)=\sum_{|a|\le D}w_a e^{ia\theta}$. Its circle supremum equals $\nn WI$. In the first branch $L>2D$, so distinct frequencies in this expansion are distinct modulo $L$. Equations~\eqref{real} and~\eqref{clear}, coefficient Cauchy--Schwarz and grid orthogonality give
\[
 K^{-2D-4n}\le\nn WI^2\le(2D+1)\sum_a|w_a|^2
 =\frac{2D+1}{L}\sum_j|W(t_j)|^2
 \le\frac{36^2(2D+1)}{L}(-\log F_L).
\]
This proves~\eqref{main}. Repeated cosine values retain their grid multiplicity. At equality $L=2D$ the endpoint frequencies can alias, so we use the integer alternative from Section 1 throughout $L\le2D$.

For $F_L\ge f_*\in(0,1)$, the first branch entails
\[
 \log L\le (2D+4n)\log K+\log\big(36^2(2D+1)(-\log f_*)\big).
\]
The right side grows at most linearly in $R+1$. The complementary branch already forces linear range in $L$. Together these give $R_*=\Omega(\log L)$ along every sequence. Exact fidelity excludes the first branch altogether.

\head{7\quad Matching support with physical gain and loss}
On the full torus $t=|d|^2=1+2(1+\cos k_x)(1+\cos k_y)\in[1,9]$. For $m'$ a nonnegative truncation index, set
\[
 S=\frac{H_0}{3}\sum_{\ell=0}^{m'}\binom{2\ell}{\ell}4^{-\ell}(1-t/9)^\ell,
 \qquad V_+=(\id-S)/2,\quad V_-=(\id+S)/2 .
\]
Take the columns of $V_\pm$ as gain and loss amplitudes, $G_\pm=V_\pm V_\pm^\dagger$, and $h=0$. The amplitude range is at most $2m'+1$. The binomial series for $(1-x)^{-1/2}$ with $x=1-t/9$ gives eigenvalues $\mp u$ of $S$ in lower and upper order, with $0\le u\le1$ and $1-u\le9(8/9)^{m'+1}=:\epsilon$ by a geometric tail.

The total rate is $(1+u^2)\id/2$, so the drift is strictly stable. In the band basis the modes have independent gain and loss, with unique stationary Gaussian covariance $G_+/( (1+u^2)/2 )$. The lower vacancy and upper occupation both equal $(1-u)^2/[2(1+u^2)]$. Hence $1-f_k\le\epsilon^2$ and $F_L\ge1-L^2\epsilon^2$. Choosing $m'+1\ge\log(9L/\sqrt{1-f_*})/\log(9/8)$ with the least admissible integer gives $R_*=O(\log L)$. This completes the unshifted comparison for fixed $0<f_*<1$. No relaxation-time estimate follows from the lower bound.
\newpage
{\LARGE\sffamily\bfseries\color{ink}Appendix A\quad Uniform lower bound under twists\par}
\head{A.1\quad Statement and actual samples}
At every size choose any $\phi_x,\phi_y$ modulo $2\pi$. Evaluate both the target and the generator on the grid
\[
 x_j=(2\pi j+\phi_x)/L,\qquad y_l=(2\pi l+\phi_y)/L,
 \qquad 0\le j,l<L .
\]
Retain Section 1 with translation invariance in this momentum basis, the same amplitude and Hamiltonian ranges, physical gain and loss Grams, and strict stability at each sample. The target fills the lower band at these momenta. The fidelity is still the probability of the full target configuration.

\textbf{Theorem 2 (uniform lower bound).} Put $b=8R$, $E=2b+2$ and $C_0=16+\log4$. For every such pair of twists, if $L>2E$ then
\begin{equation}
 \boxed{\displaystyle -\log F_L\ge
 \frac{L\,8^{-2E-2}e^{-8C_0b}}{36^2(2E+1)}.}\label{twisted}
\end{equation}
Otherwise $R\ge\max\{0,\lceil(L-4)/32\rceil\}$. In particular $F_L\ge f_*>0$ requires $R_*=\Omega(\log L)$ uniformly, even along size-dependent twists.

\textbf{Proof.} In the first branch $L\ge5$. Choose an actual row nearest zero, so $|y|\le\pi/L$ modulo $2\pi$. Write $z=e^{ix}$, $z_j=e^{ix_j}$ and
\[
 c=2(1+\cos y)\in[2,4],\qquad t(z)=1+c+\tfrac c2(z+z^{-1}).
\]
At samples $t_j=t(z_j)$ is the exact squared energy in $[1,9]$. The block argument in Section 2, before averaging, gives $0\le t_j-s_j^2\le36\delta_j$ and $\sum_j\delta_j\le-\log F_L$. Reflection need not preserve the grid since $z_j^L=e^{i\phi_x}$ while $z_j^{-L}=e^{-i\phi_x}$.

\head{A.2\quad Transfer without reflected samples}
Sections 3 and 4 give determinant and numerator degrees $b,b+1$ as upper bounds on this row. Normalize both by the largest sampled determinant modulus, positive by pointwise stability. Call the resulting Laurent polynomials $B,N$. Thus $N(z_j)=s_j B(z_j)$ and $\max_j|B(z_j)|=1$. Form
\[
 W=N^2-tB^2,\qquad Q=z^E W=\sum_{a=0}^{2E}q_a z^a .
\]
Here $E$ bounds the unpaired Laurent degree, unlike $D$ in Theorem 1. Fix the Laurent coefficients before complex evaluation. At samples $|Q(z_j)|^2=|B(z_j)|^4(t_j-s_j^2)^2\le36^2\delta_j$. The identity
$L^{-1}\sum_j z_j^{a-a'}=e^{i(a-a')\phi_x/L}\id_{L\mid(a-a')}$ gives orthogonality for $L>2E$. For every $|w|\le1$,
\begin{equation}
 |Q(w)|^2\le(2E+1)\sum_a|q_a|^2
 =\frac{2E+1}{L}\sum_j|Q(z_j)|^2
 \le\frac{36^2(2E+1)}{L}(-\log F_L).\label{transfer}
\end{equation}
\newpage
\head{A.3\quad One circle and an odd winding number}
Factor $t=c(z+r)(z+1/r)/(2z)$, where $r+1/r=2+2/c$ and $0<r<1$. Thus $3/8<(3-\sqrt5)/2\le r\le1/2$. On every positively oriented circle $\Gamma_\rho$ given by $|z+r|=\rho$, $1/8\le\rho\le1/4$, we have
\[
 1/8\le|z|\le3/4,\qquad |z+1/r|\ge5/4,\qquad |t(z)|\ge1/8 .
\]
The disk contains the simple zero $-r$ and excludes both $0$ and $-1/r$.

Choose a sample $z_*$ with $|B(z_*)|=1$. The polynomial $P=z^b B$ has $m\le2b$ roots $\alpha_i$ counted with multiplicity. Put $a_i=|\alpha_i+r|$. On the whole circle,
\[
 |P(z)|=\prod_{i=1}^m\frac{|z-\alpha_i|}{|z_*-\alpha_i|}
 \ge\prod_{i=1}^m\frac{|\rho-a_i|}{a_i+3/2}.
\]
Each factor on the right is at least $1/4$ for $a_i>2$, and at least $|\rho-a_i|/4$ otherwise. The mean negative part of $\log|\rho-a_i|$ over the radius interval is at most $8\int_{-1}^1-\log|v|\,dv=16$. Sum the logarithmic bounds before choosing a radius. Some single radius gives a product at least $e^{-m C_0}$, including the empty product case. Hence on this entire circle $|B|\ge|P|\ge e^{-2b C_0}$.

If $|W|<|tB^2|$ everywhere on that circle, the loop $U=N^2/(tB^2)$ lies in $|U-1|<1$ and has zero winding about zero. This supposition also excludes zeros of $N$ on the loop. But $t$ winds once, so
\[
 \operatorname{wind}U=2\operatorname{wind}N-2\operatorname{wind}B-1
\]
is odd. This boundary argument allows zeros inside the circle and uses no square-root branch. Some $w$ on it therefore has $|Q(w)|\ge8^{-E-1}e^{-4bC_0}$. Equation~\eqref{transfer} proves~\eqref{twisted}. Taking logs as in Section 6 gives the uniform order. For $L\le2E$ the stated integer bound follows directly from $2E=32R+4$.\hfill$\square$

\head{A.4\quad Scope of the explicit upper bound}
Restrict to implementations admitting the same shift $\Delta=(\phi_x,\phi_y)/L$ in the target and both Section 7 amplitude symbols, with their complex coefficients allowed. On an unshifted label $k$, each column transforms as
\[
 V(k+\Delta)=\sum_u (e^{iu\cdot\Delta}V_u)e^{iu\cdot k}.
\]
This changes no displacement. Taking the Grams after the shift preserves positivity and the total rate bound. The full-torus estimate in Section 7 gives the same $F_L\ge1-L^2\epsilon^2$ on these $L^2$ samples. Thus the matching upper bound holds for this common-shift implementation at $0<f_*<1$. Theorem 2 alone makes no upper-bound claim for other implementations.
\head{AI and data disclosures}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

No external datasets were used or generated.

\end{document}